\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=2.6cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,enumitem,microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb Z}

\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}

\hypersetup{pdftitle={Simple prime factors of products of consecutive integers},pdfauthor={Danny Plymesser}}
\newcommand{\Real}{\operatorname{Re}}

\title{Simple prime factors of products of consecutive integers}
\author{Danny Plymesser}
\date{Version 1.0.0, 16 December 2026}

\begin{document}

\begin{abstract}
We give a conditional proof of Erd\H{o}s Problem~\#137.
Assuming the spectral and progression results of OpenAI on the
Erd\H{o}s--Mollin--Walsh conjecture and the arithmetic results of
Section~\ref{sec:inputs}, we show that every
product of at least three consecutive positive integers has a prime
divisor of multiplicity one. For intervals of length at least $1050$, a reciprocal quadratic
construction forces the largest term of a counterexample to be less
than the cube of the length, contradicting the arithmetic lower bound. At intermediate lengths the spectral
inequality can fall short of bounding the largest term. By retaining
the contribution of odd valuations we bound the product of two
squarefree kernels instead. For lengths $11$ through $28$ a single
continued-fraction calculation then suffices above a fixed threshold.
Ideal lattices and divisibility by prime cubes give finite searches
for the other lengths. The supplement includes Lean proofs of the
arithmetic inputs and a deduction for all lengths conditional on
further estimates and finite search results. AI systems contributed to the discoveries,
proofs and exposition. Section~\ref{sec:status} describes their use and
the scope of verification. There has been no human mathematical review.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

A positive integer $m$ is \emph{powerful} if $p^2\mid m$ for every prime
$p\mid m$. Write $p\parallel m$ if $p$ divides $m$ exactly once, and put
\[
 F_k(n)=(n+1)(n+2)\cdots(n+k).
\]
Erd\H{o}s and Selfridge \cite{ES} proved that $F_k(n)$ is never a
perfect power for $n\ge1$ and $k\ge2$. Erd\H{o}s asked whether
$F_k(n)$ must have a prime divisor of multiplicity one for every
$k\ge3$ \cite[Problem~\#137]{Bloom}.

\subsection{Consecutive powerful numbers}
The solutions of $u^2-8v^2=1$ with $v>0$ give infinitely many pairs
$8v^2,u^2$ of consecutive powerful numbers \cite{Golomb,Walker}.
For three terms there are two questions. One asks whether three
consecutive integers can each be powerful \cite{Erdos76,ErdosManitoba}.
The other asks whether their product can be powerful. If the centre
is even, the three terms are pairwise coprime and the questions
coincide. If it is odd, one neighbour is divisible by $2$ exactly
once and the other by at least $4$. The prime $2$ then obstructs
the first condition but gives no obstruction to the second.
This distinction persists at larger lengths, where every prime
below $k$ can divide more than one term.

\subsection{Results}
The counting argument of \cite{Counting} bounds the number of
exceptional starts up to $x$ by $O_\varepsilon(x^{77/320+\varepsilon})$
uniformly in $k\ge3$. We give the following conditional answer to
Erd\H{o}s Problem~\#137. Under the stated hypotheses the count is zero.

\begin{theorem}\label{thm:main}
Assume Theorems~1.1, 3.5 and 15.3 and Lemmas~2.7 and 15.12 of
\cite{EMW}, with the normalizations of Sections~\ref{sec:cited}
and~\ref{sec:spectral}, and the arithmetic results in
Section~\ref{sec:inputs}. For every $n\ge0$ and $k\ge3$ there is a
prime $p$ such that $p\parallel F_k(n)$.
\end{theorem}

The proof also uses the finite computations in
Sections~\ref{sec:short}--\ref{sec:lattice} and~\ref{sec:pair}--\ref{sec:large}.
Section~\ref{sec:status} specifies which parts have been checked independently.

\subsection{Method}
The spectral inequality of \cite{EMW} assigns a gain to each of
several terms of the interval. A total gain above one bounds the
height of the largest term. At $k=11$ the gain obtained here is only
$0.9972987$. We retain the contribution of primes with odd valuation.
It bounds the product of two squarefree kernels tightly enough to
enumerate the corresponding pairs by continued fractions.
For shorter intervals we enumerate possible centres in ideal lattices.
For longer ones we use divisibility by prime cubes to test the
intervals left by the height bound.

\subsection{What is not claimed}
The conclusion concerns a single simple prime factor. The question
whether the minimum number of such factors tends to infinity with $k$
\cite[p.~27]{Erdos82} is stronger. The argument uses no $abc$
hypothesis. It is conditional on the inputs in Theorem~\ref{thm:main}
and uses finite computations. In particular, the results we use
from the preprint \cite{EMW} of 14 December 2026 are external
hypotheses. We have no independent verification of their proofs,
and the Lean formalization here assumes their consequences.

\subsection{Formal status}\label{sec:formalstatus}
The Lean proofs include the arithmetic inputs, the count of terms
divisible by prime cubes and the deduction for all lengths from
explicit hypotheses. These hypotheses include spectral estimates
and completeness of finite searches. A further Lean deduction supplies
the small-start search at lengths $12$--$28$, leaving $13$ premises.
A separate formalization of Appendix~\ref{app:premises} gives
the same conclusion (Section~\ref{sec:status}).

\begin{table}[htbp]
\caption{Proof of Theorem~\ref{thm:main} by length. The inputs
(i) and (ii) are given in Section~\ref{sec:inputs}. The three-term
estimate \eqref{eq:three} and the spectral inequality \eqref{eq:spec}
come from \cite{EMW}.}\label{tab:map}
\centering
\setlength{\tabcolsep}{3pt}
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{.265\linewidth}>{\raggedright\arraybackslash}p{.26\linewidth}>{\raggedright\arraybackslash}p{.285\linewidth}@{}}
\toprule
$k$ & Input and method & Restriction & Last step\\
\midrule
3--5 & Progressions, \eqref{eq:three} and ideal lattices
 & $54$ odd centres at three, six classes at four
 & Test neighbours and delete an endpoint at five (Sections~\ref{sec:short}--\ref{sec:lattice}).\\
\addlinespace
6--10 & Residues, progressions and \eqref{eq:three}
 & A centre at scale one or two
 & Lattices for small $b$, direct tests above the cutoff (Section~\ref{sec:short}).\\
\addlinespace
11--28 & (i), \eqref{eq:three} and \eqref{eq:spec} with $D=10$
 & Two kernels of product below $65\cdot10^6$ for $a>5\cdot10^8$
 & Continued fractions and a sieve for small starts (Section~\ref{sec:pair}).\\
\addlinespace
29--32 & (i) and \eqref{eq:spec} with $D=28$
 & Two kernels at most $3000$ each, or $M<31\cdot10^{16}$
 & Pair search or four prime cubes (Sections~\ref{sec:pair}--\ref{sec:cubes}).\\
\addlinespace
33--359 & (i) and \eqref{eq:spec} with three forms
 & Height bounds and at least three prime cubes
 & Test placements of cubes (Section~\ref{sec:cubes}).\\
\addlinespace
360--1049 & (i), (ii) and the reciprocal quadratic in \eqref{eq:spec}
 & A term divisible by $p^3$ with $p\ge k$
 & Sieve its multiples below the height bound (Section~\ref{sec:large}).\\
\addlinespace
$\ge1050$ & (i) and the reciprocal quadratic in \eqref{eq:spec}
 & $M<k^3$ & Contradiction to (i), with no search over starts.\\
\bottomrule
\end{tabular}
\end{table}

\section{Set-up}\label{sec:setup}
\subsection{Notation}

Write $a=n+1$, $M=n+k$ and $H=\log M$, with natural logarithms. Put
\[
 P(x)=\prod_{p\parallel x}p,\qquad
 K(x)=\prod_{v_p(x)\ {\rm odd}}p,\qquad
 T(x)=\prod_{p^3\mid x}p .
\]
Thus $x/K(x)$ is a square. If $F_k(n)$ is powerful and $p\ge k$,
then in each term the valuation at $p$ is zero or at least two,
and an odd valuation is at least three.

\begin{table}[htbp]
\caption{Notation by section. The interval is always $[a,M]$,
of length $k$ and height $H$. A letter without an argument,
such as $P$, may denote a value of the corresponding function.}\label{tab:notation}
\centering
\begin{tabular}{@{}lp{.71\linewidth}@{}}
\toprule
Sections & Quantities used there\\
\midrule
\ref{sec:short}--\ref{sec:lattice}
& At the centre $N$, $P=P(N)$, $R=P(N+1)$ and $S=P(N-1)$.
Here $h^2=N/(P b^3)$. In Section~\ref{sec:lattice}, $m$ is an ideal norm and $s,t$ are vectors.\\
\addlinespace
\ref{sec:spectral}--\ref{sec:forms}
& $L$ is the spectral parameter, $R=L-1$ and $h_j$ is a target length.
$D$ separates the branch terms, $g$ is the content and $m=k-D$ counts translations.\\
\addlinespace
\ref{sec:pair}--\ref{sec:cubes}
& In Section~\ref{sec:pair}, $A,B$ are kernels and $\rho=(u,v)$
is the common multiplier. In Section~\ref{sec:cubes}, $A,B$ are cube
moduli and $N_k$ counts terms.\\
\addlinespace
\ref{sec:large}
& $N_X/D_X=X/d$ in lowest terms, $g_X=(X,d)$ and $R=L-1$.
There are $m=k-2x_0$ centres. The primitive target length is
$h=\sqrt{u^2+v^2}$.\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Arithmetic inputs}\label{sec:inputs}
We use the following separately formalized results obtained by the
Erd\H{o}s--Selfridge method.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item If $k\ge3$ and $F_k(n)$ is powerful, then $M\ge k^3$.
\item If $360\le k\le1049$ and $n\ge k^2$, then some prime $p\ge k$
has odd valuation in $F_k(n)$.
\end{enumerate}
In particular the kernels of the terms of a putative example are
distinct. Indeed consecutive numbers of the form $b u^2$ for fixed
$b$ are spaced by more than $2\sqrt a$ once the smaller is at least
$a$, and $2\sqrt a>k$ by (i). In Section~\ref{sec:large},
(i) supplies the lower bound which contradicts the spectral upper
bound for every $k\ge1050$. For $360\le k\le1049$, (ii) forces a
prime cube in the interval, which makes a search over multiples
of such cubes sufficient.

\section{Results from the literature}\label{sec:cited}

\subsection{Counting and finiteness}
Tao \cite{Tao} studies products of consecutive integers with
restrictions on their prime factors, including powerful products.
The upper bounds in \cite{Counting} address the same counting
problem. For an approach to finiteness in Lean under a
Granville--Langevin radical bound see Hughes \cite{Hughes}.
Prizmic \cite{Prizmic} reports a Lean proof of finiteness using
OpenAI's $abc$ theorem. Finiteness still allows exceptional products.
The role of $abc$ in questions about squarefree values and powerful
binomial coefficients is discussed by Granville
\cite{Granville,GranvilleBinomial}. Assuming $abc$, Venkat
\cite[Theorem~1.1]{Venkat} identifies, for all sufficiently large
$k$, the minimum number of simple prime factors of $F_k(n)$ with
the number of Ramanujan primes at most $k$. We do not use these
conditional estimates or the effective $abc$ estimate of \cite{ABC}.

\subsection{Progressions and products}
Bajpai, Bennett and Chan \cite{BBC} study arithmetic progressions of
squarefull numbers. Chan \cite{Chan} treats a restricted case of
three consecutive powerful numbers with a cube in the middle.
Sahir \cite[\S10]{Sahir} gives the parity reduction for the product
of three consecutive integers. The computational review in
\cite{Community} reports an exclusion for centres $1<N\le10^{18}$.
For bounded ranges and particular families see also Kawane
\cite{Kawane} and, for triples containing a cube-full term, Jain
\cite{Jain}.
We use the parity reduction. Our treatment of odd centres uses a
kernel-dependent height bound and covers the full resulting range
without assuming that finite check.

\subsection{The estimates used here}
We use Theorem~1.1 of \cite{EMW} for progressions of three powerful
numbers of common difference one or two. We also use the spectral
inequality of \cite[Theorem~3.5]{EMW}, with the local estimate of
\cite[Lemma~15.12]{EMW}. We give its normalizations in
Section~\ref{sec:spectral}, where we choose the quadratic forms to
which it is applied. For short intervals the following consequence
from the same paper suffices.

For $N\ge2$ set
\[
 E_+(N)=\prod_{p^m\parallel N,\ m\ge4}p^{m-3},\qquad
 W_*(N)=N T(N)^{3.09}E_+(N)^{1.801}.
\]
With $A_0=2-19/(6\sqrt3)$ and $Y=2-2/\sqrt3$, the case $D=1$
of \cite[Theorem~15.3]{EMW} gives
\begin{equation}\label{eq:three}
 A_0\log W_*(N)<C_2+Y\log P(N)+\frac{7}{2\sqrt3}\log P(N^2-1).
\end{equation}
The upper bounds for $C_2$ at $v_2(N)=0,1,2,\ge3$ are respectively
$15.625,14.22431,13.1952,13.3491$. Throughout the short-interval
argument write
\begin{equation}\label{eq:bh}
 N=P b^3 h^2,\qquad P=P(N),\qquad b=K(N)/P .
\end{equation}
Here $b$ is squarefree, $(P,bh)=1$, and
$P b^{6.09}h^2\le W_*(N)$. Hence a bound on $W_*$ first bounds $b$,
and for each $b$ it bounds $h$.

\section{Short intervals}\label{sec:short}

\subsection{Three, four and five terms}
For three terms write $N=a+1$. If $N$ is even the three terms are
pairwise coprime, so each is powerful. This contradicts
\cite[Theorem~1.1]{EMW}. For $N$ odd one neighbour has a simple
factor $2$, which ceases to be simple in the product since $4$ divides
the other neighbour \cite[after Theorem~1.2]{EMW}. Here we use
$(N,N^2-1)=1$, which gives $P(N)=P(N^2-1)=1$. Thus $\log_2 W_*(N)<131.27$ by
\eqref{eq:three}. Since $N=b^3h^2$, this implies
$b^{609}<2^{13127}<3\,081\,088^{609}$.
We enlarge the search to $b\le3\,081\,255$ and
$N b^{3.09}\le2^{131.30}$, imposing both cutoffs independently.
Within this range we enumerate $N>1$ for which $N$ and the odd part
of $N+1$ are powerful.
The enumeration in Section~\ref{sec:lattice} gives $54$ distinct
centres. For each there is a certified odd prime $p\parallel N-1$.

For four terms the only primes which can occur simply in a term
are $2$ and $3$. Neither triple can have powerful product. Testing
these two assertions for $a$ modulo $36$ leaves the following cases.
The centre is $N=a+1$ for $a\equiv3,9,21$ and $N=a+2$ otherwise.
The last two columns give the relaxed bound on $\log_2(Nb^{3.09})$
and the number of nontrivial records, counting a centre once
for each search mode in which it occurs.
\[
\begin{array}{cccrr}
\toprule
 a\bmod36&P(N)&P(N^2-1)&\text{bound}&\text{records}\\
\midrule
9,24&2&1&124.50&12\\
3,30&1&3&130.85&59\\
12,21&2&3&143.12&26\\
\bottomrule
\end{array}
\]
Here $N$ is even. In the middle row \eqref{eq:three} gives
\[
 \log_2(N b^{3.09})<
 \frac{13.3491+7\log3/(2\sqrt3)}{A_0\log2}<130.80.
\]
The integer part of $2^{13080/609}$ is $2\,920\,598$, since
\[
 2\,920\,598^{609}<2^{13080}<2\,920\,599^{609}.
\]
The search used the slightly larger cutoff $b\le2\,935\,005$.
The relaxed exponent $130.85$ applies within that range.
The search allows extra centres. There are $86$ distinct values of
$N$ among the $97$ records. Imposing the indicated centre residues
modulo $36$ leaves $9,4,1$ records respectively. Already for the
full list, each $N-1$ has a simple prime at least $5$.
In the last row it suffices to search $b\le9\,930\,005$. Above this limit
$18b^{6.09}>2^{143.12}$, so $h$, which is odd, equals one.
But $2b^3\equiv0,2,7\pmod9$ whereas $N\equiv4,5\pmod9$.

\subsection{Deleting an endpoint}
Suppose that the product of $s+1$ consecutive terms is powerful.
A prime $p$ occurring simply after deletion of an endpoint must
divide that endpoint as well, so $p\le s$. The remaining product
is divisible by $s!$, so $p^2\nmid s!$. For $s=4,6,10$ the only
possibilities are respectively $3,5,7$. In each case $p\nmid s$,
so one may delete an endpoint not divisible by $p$. This leaves
a powerful product of length $s$. In particular the exclusion at
length four implies that at five, and six implies seven. The
implication from ten to eleven gives a second check at the first
length treated in Section~\ref{sec:pair}.

\subsection{Choosing a centre}\label{s:centres}
For $6\le k\le10$ inspect $a$ modulo $\prod_{p<k}p^2$. Reject a
residue if some $p<k$ divides just one term and divides it simply.
In any remaining interval a subproduct is powerful precisely when
there is no such single simple occurrence within the subinterval,
under our assumption about primes $p\ge k$. Reject a residue if
it forces a powerful subproduct of an already excluded length, or
three individually powerful terms in progression of difference two
\cite[Theorem~1.1]{EMW}. We can also use the preceding searches
at any interior even centre with their prescribed simple parts.

One qualification is needed here. The congruence modulo $9$ used
in the last row of the table need no longer hold. In the omitted
range up to $b=10\,538\,837$ we still have $N=2b^3$. For an
unscaled centre one tests the four possible interior positions of
$N$ in a six-term interval. A simple occurrence of a prime at least
$11$ in each such placement suffices, since the prime occurs only
once in the full interval. This test, including the explicit witnesses
for the last $162$ values of $b$, excludes the additional range.

For $k=6,7,8$ testing subintervals of lengths three through five and the
step-two progressions leaves an even interior centre $N$ with
\[
 P(N)=3\ \text{or}\ 6,\qquad P(N-1)=P(N+1)=1,\qquad
 N\equiv2,3\pmod5
\]
whenever none of the preceding exclusions applies. The modulus is
$900$ for $k=6,7$ and $44100$ for $k=8$. For $P=3,6$ respectively,
\eqref{eq:three} gives $b\le709\,330,\,2\,559\,690$. For $P=3$ the lattice search through
$b=10\,000$ gives $14$ centres. For $P=6$ it gives none through
$b=100\,000$. Each of the $14$ has a simple odd prime on
the left. Direct enumeration of $(b,h)$ above the two cutoffs gives
no remaining placement.

For $k=9,10$ the same residue tests give the counts below. The
columns successively impose the condition on the entire product,
the exclusions at lengths $3$ through $8$, the progression test,
and the previous unscaled centre exclusions.
\[
\begin{array}{crrrr}
\toprule
 k&\text{entire product}&\text{subintervals}&\text{progressions}
 &\text{centres}\\
\midrule
 9&14\,364&1\,224&1\,008&528\\
 10&22\,500&3\,592&3\,004&1\,488\\
\bottomrule
\end{array}
\]
The first modulus is $44100=2^2 3^2 5^2 7^2$. We need one more
binary digit to examine the even terms after division by two.
For each surviving residue $a_0$ test $a_0$ and $a_0+44100$ modulo
$88200$. For $d=1,2$ the resulting list runs from
$\lceil a/d\rceil$ to $\lfloor M/d\rfloor$.

\smallskip\noindent\emph{Claim.} These two lifts suffice for the simple-prime
tests on both lists.
\begin{proof}
Shifting $a$ by $88200$ shifts both endpoints and each intervening
entry by $88200/d$, a multiple of all four prime squares. Thus the
positions at which each of $2,3,5,7$ occurs simply are unchanged.
Any larger prime divides at most one original term and is prime to
$d$, so it cannot occur simply in either list of a counterexample.
\end{proof}
Apply the
subinterval and progression tests to each list. Among the interior
even centres $N$ of either list choose one covered by an earlier
pair search if possible, then one with least upper bound from
\eqref{eq:three}. The following table gives the remaining possibilities.
Here $R=P(N+1)$, $S=P(N-1)$, $N b^{3.09}<2^E$, and $b_0$ is the
last value assigned to the lattice search. Both orders of unequal
$R,S$ are included.
\begin{equation}\label{eq:shortrange}
\begin{array}{ccrrr}
\toprule
 P&R,S&E& b_{\max}&b_0\\
\midrule
 1&1,5&140&7\,836\,395&100\,000\\
 1&1,7&146&15\,013\,062&150\,000\\
 2&1,3&144&10\,538\,837&9\,930\,005\\
 3&1,1&120&709\,330&10\,000\\
 3&1,5&148&15\,900\,800&200\,000\\
 6&1,1&133&2\,559\,690&100\,000\\
 7&1,1&126&1\,224\,203&8\,192\\
 14&1,1&139&4\,417\,663&100\,000\\
\bottomrule
\end{array}
\end{equation}
For example the bounds on $b$ are the integer parts of
\[
 \exp\left(\frac{C_2+(Y-A_0)\log P+
             7\log(RS)/(2\sqrt3)}{6.09 A_0}\right),
\]
taking $C_2=14.22431$ for even $P$ and $13.3491$ otherwise.
For each allowable $N\bmod44100$ we retain the classes of $b\bmod210$
for which \eqref{eq:bh} is possible modulo the four prime squares.
At an odd prime a unit lift changes the right side by a square
factor, and a nonunit cube vanishes. At $2$ use that $N$ is even.

On $2^i\le b<2^{i+1}$ a safe integer cutoff for $N$ is
$\lfloor 2^{E+16}/(b^3\lfloor 2^{16+0.09i}\rfloor)\rfloor$.
The inner floor is obtained by taking an integer hundredth root.
For $P=3,6$, $R=S=1$ and $b\le b_0$, the search reuses
the earlier pair list when $P b\equiv2,3\pmod5$. In these rows
$5\nmid N$ by the centre table, so $N=P b(bh)^2$ also lies in
one of these two classes. To check the earlier height cutoffs,
retain the constants in \eqref{eq:three} before rounding to $E$.
Here $N b^{3.09}$ still contains $P$. The coefficient of
$\log P$ is $Y$ in this comparison, whereas dividing by $P$
to bound $b^{6.09}$ above gives $Y-A_0$. Since $RS=1$,
\[
 \log_2(N b^{3.09})<
 \frac{C_2+Y\log P}{A_0\log2}
 <\begin{cases}119.96&P=3,\\132.23&P=6.\end{cases}
\]
Both fit the earlier searches, since $119.96<120$ and
$2^{132.23}<20\cdot2^{128}$. Every centre on the earlier lists
has a simple prime in $N-1$ itself. This excludes the pair even
when the centre was obtained after division by two.

Above $b_0$ enumerate $h$ in the permissible residue classes. A
witness in a six-term interval around $N$ need not transfer to
$2N$. We therefore check these ranges afresh for scaled centres.
A simple prime at least $11$ within distance $d$ of $dN$ excludes
every placement with this centre. So do two such occurrences on
opposite sides at distances with sum at most $9$. Otherwise test
$(N+1)/R$ and $(N-1)/S$ for powerfulness. After trial division up
to the next possible prime $p$, a powerful remainder below $p^5$
must be a square or a cube. An odd exponent would require at least
three factors and a different prime at least two more.
The direct part of \eqref{eq:shortrange} comprises $731\,130\,596$
trials with $31\,766$ further checks, none unresolved.

\subsection{Shortening the searches}\label{sec:shorten}

We can shorten the enumeration by using both neighbours of a
centre, even when the search tests only the right neighbour.

\begin{lemma}\label{lem:cuberoot}
For each integer $3\le b\le16\,000\,000$ there is a prime
$p\ge11$ occurring simply in $b^3-1$ or $b^3+1$.
\end{lemma}
\begin{proof}
If $p\ge11$ occurs simply in $b-1$, it does not divide
$b^2+b+1=(b-1)(b+2)+3$, so it occurs simply in $b^3-1$.
Otherwise write $b-1=cz^2$ with $c$ squarefree. Put $e=(c,210)$
and $u=c/e$. Every prime of $u$ exceeds $7$ and divides $z$.
Consequently
\[
 b=1+eu^3v^2,\qquad e\mid210,\quad u,v\ge1.
\]
The sum of $\lfloor\sqrt{15\,999\,999/(eu^3)}\rfloor$ over $e,u$
is $51\,597$, where we sum over every $u\ge1$, including those
divisible by $2,3,5$ or $7$. This enlarges the set to be checked
and counts repetitions as well as the single case $b=2$.
For each remaining entry the certificate gives a prime and checks
both divisibility and nondivisibility by its square. The proof of
\path{Cube.cubes} in \path{lattice/CubeClosure.lean} verifies that
the tables run through the full ranges of $u$ and $v$.
\end{proof}

At length three, $h$ is odd and the lemma excludes $h=1$.
At length four, substituting $P b^3h^2$ for $N$ modulo $36$
gives the three lower bounds on $h$ below. For example, if
$N\equiv10,26\pmod{36}$, then $P=2$, $h$ is odd and
$2b^3h^2\equiv\pm1\pmod9$. Thus $h\equiv\pm2\pmod9$, so $h\ge7$.

At lengths nine and ten, all the retained centre residues with
$P=1$ satisfy $N\equiv\pm1\pmod9$ and $5\nmid N$. Hence
$h\equiv\pm1\pmod9$. If $h=1$, then $b\ge3$ by $M\ge k^3$.
Lemma~\ref{lem:cuberoot} excludes both placements, since doubling
a neighbour preserves its simple odd prime. This gives $h\ge8$.
When $RS=5$ the centre table further gives $2\le N\bmod7\le5$.
For $h=8$ we would have $N\equiv b^3\equiv0,\pm1\pmod7$.
The next possibility, $h=10$, contradicts $5\nmid N$.

Write $m$ for the resulting lower bound on $h$ and $E$ for an
upper bound on $\log_2(Nb^{3.09})$. Each entry $B$ in the last
column satisfies
\[
 (Pm^2)^{100}b^{609}\le N^{100}b^{309}\le 2^{100E}
      <(Pm^2)^{100}(B+1)^{609}.
\]
\[
\begin{array}{clcrrr}
\toprule
k&\text{Centre condition}&P&m&E&B\\
\midrule
3& N\text{ odd}&1&3&131.27&2\,147\,899\\
4& N\equiv10,26\pmod{36}&2&7&124.50&671\,575\\
4& N\equiv4,32\pmod{36}&1&2&130.80&2\,326\,009\\
4& N\equiv14,22\pmod{36}&2&5&143.12&6\,244\,174\\
9,10& RS=5&1&17&140&3\,282\,021\\
9,10& RS=7&1&8&146&8\,322\,039\\
\bottomrule
\end{array}
\]
The bounds $b\le B$ apply to a counterexample. The counts above
refer to the original, larger ranges.

\section{The pair enumeration}\label{sec:lattice}

We give the details of the finite search used in Section~\ref{sec:short}.
It is an adaptation of \cite[\S16]{EMW}. Factoring the right neighbour
in an imaginary quadratic order avoids a search over units of positive
rank.

\begin{lemma}\label{lem:pair}
Let $N=P b^3 h^2$ be even as in \eqref{eq:bh}, and suppose that
$R=P(N+1)$ is one or a prime. Put $K=P b$, $\omega=\sqrt{-K}$
and $\mathcal O=\Z[\omega]$. There are ideals $I,J$ of norms $R,m$
respectively, where
\[
 J=(m,x+\omega),\quad mc=x^2+K,\quad
 0\le2x\le m\le c,\quad (m,2x,c)=1,
\]
and primitive vectors $t\in\bar I J^3$, $s\in I\bar J^2$ such that
\begin{equation}\label{eq:lattice}
 \Real(t^2s^3)=\pm R^2m^6,\qquad
 q(t)^2 q(s)^3=(N+1)/R .
\end{equation}
Here $q$ on an ideal is the squared complex absolute value divided
by its index in $\mathcal O$.
\end{lemma}

\begin{proof}
The element $\alpha=1+bh\omega$ has odd norm $N+1$ prime to $K$.
Its ideal and the conjugate ideal are coprime since their sum contains
$2$. All prime divisors are away from the possible conductor $2$.
Writing each exponent at least two as a sum of twos and threes gives
\[
 (\alpha)=I U^2 V^3 .
\]
Take $I=\mathcal O$ if $R=1$. Otherwise the possibilities are
$(R,r+\omega)$ for the roots of $r^2\equiv-K\pmod R$.

Take an integral invertible ideal $J$ of least norm in the class
$[UV]^{-1}$. It is primitive. The gcd of the second coordinates of
its elements divides the first coordinates too, by multiplication
by $\omega$, so this gcd is one. Triangular reduction gives the
displayed basis with $|2x|\le m$, and we can conjugate the whole
factorization. The conjugate of $(x+\omega)J^{-1}$ is integral in
the class of $J$, giving $c\ge m$. The relation $J\bar J=m\mathcal O$
gives the primitivity condition on $(m,2x,c)$. In particular $3m^2\le4K$.

Both $U\bar I J^3$ and $VI\bar J^2$ are principal by the class
relation $[I][U]^2[V]^3=1$. For generators $t,s$, their product
$t^2s^3$ generates $(\alpha)R^2m^6$. Units can be absorbed in the
generators since $(2,3)=1$. Division of either vector by a rational
prime in its lattice would put that prime as an ideal factor into $U$
or $V$, which is impossible by coprimality with the conjugate.
Taking real parts and norms proves \eqref{eq:lattice}.
\end{proof}

\subsection{Odd centres at length three}
Here $P=1$, $K=b$. For $b\equiv1\pmod4$, the prime
$I=(2,1+\omega)$ satisfies $I^2=(2)$ and occurs once in $(\alpha)$.
Write $(\alpha)=IU^2V^3$ and take $[J]=[IUV]^{-1}$.
The principal ideals are now $UJ^3,VI\bar J^2$. The right sides
in \eqref{eq:lattice} become $\pm2m^6$ and $(N+1)/2$.

For $b\equiv3\pmod4$ take the maximal order and $\alpha/2$, of trace
one and norm $(N+1)/4$. The simple part of this norm is $R=1$ unless
$v_2(N+1)=3$, when $R=2$ and we try both primes above $2$.
The preceding proof applies with trace in place of real part,
right sides $\pm R^2m^6,(N+1)/(4R)$, and
$J=(m,(r+\omega)/2)$, $4mc-r^2=b$, $1\le r\le m\le c$,
$(m,r,c)=1$.

\subsection{Enumeration and completeness}
At least one normalized norm in \eqref{eq:lattice} is at most the
fifth root of the upper bound on the right. Try both choices.
A reduced lattice basis $u,v$ with
$-|u|^2/2\le\langle u,v\rangle\le0$ and $|u|\le|v|$
gives three sectors with successive rays $u,u+v,v,-u$.
They cover up to sign and consecutive rays form a basis with
nonnegative inner product. Enumerate the primitive short vectors
in these coordinates. For the other lattice test boundary rays
and insert sums of adjacent rays recursively. The subtractive
Euclidean algorithm reaches each primitive interior vector, and
the norm of the sum is a lower bound for all interior norms.

For fixed short vector the remaining real-part or trace equation,
divided by its right-hand factor, is a binary form equal to $\pm1$.
The coefficients before binomial factors are integral by ideal
multiplication. If all have the same weak sign there is no interior
solution. A nonzero mixed term has multiplicity at least two, and
two nonzero endpoint terms also suffice. A sole endpoint monomial
is impossible since the real part of a nonzero scalar times a
second or third power has distinct real projective zeros.
These two stopping tests suffice for the subdivision.

In the real-part case write the two rays as $u+v\omega,w+z\omega$, where
$\omega^2=-K$, and the multiplier as $r+s\omega$. Before division
by the common denominator, the real-part forms have discriminants
in the following normalizations, with $D=uz-vw$ and $Q=r^2+Ks^2$.
For coefficients $(a,2b,d)$ and $(a,3b,3c,d)$ one obtains
\[
 ad-b^2=-KQD^2,\qquad
 a^2d^2-6abcd+4ac^3+4b^3d-3b^2c^2=-4K^3Q^2D^6.
\]
Neither vanishes. Dividing by a nonzero common factor preserves
nonvanishing, as does either substitution $(i,j)\mapsto(i+j,j)$
or $(i,j)\mapsto(i,i+j)$. Thus the same sign test is valid at every
stage. The norm of the inserted ray increases strictly down either
branch because the adjacent inner products are nonnegative.

\subsection{An integral version of the reduction}
The Lean proof uses an alternative to the least-ideal argument.
Let $\alpha$ denote the element of the order used above (the
element of trace one in the half-integral case). Put
$\operatorname{Norm}(\alpha)=R u^2v^3$ and $g=uv$.
In the ordinary even-centre and trace-one cases start with
\[
 J=(g,\bar\alpha),\qquad t=u\bar\alpha,\qquad s=\alpha.
\]
For instance $\alpha t=R g^3$. Since the trace of $\alpha$ is
coprime to $g$, the factor $\alpha$ is invertible modulo $J^3$.
This gives $t\in J^3$, and $t\in(R,\bar\alpha)$ supplies the
remaining coprime factor. Likewise $\bar\alpha s$ is a multiple
of $g^2$. In the ramified case at two take $R=2$ and double the
initial index and both vectors. Here $(2,\alpha)^2$ contains
$2$ since it contains both $4$ and $\operatorname{Norm}(\alpha)$,
twice an odd number.

Write $J=(m,z)$ with second coordinate of $z$ equal to $\pm1$.
Translate $z$ by an integral multiple of $m$ to make
$|\operatorname{Tr}(z)|\le m$. If $\operatorname{Norm}(z)=mc$
with $c<m$, put $J'=(c,\bar z)$. The identity
$mJ'=\bar z J$ gives integral vectors
\[
 t'=(\bar z/m)^3t,\qquad s'=(z/m)^2s .
\]
The norms divided by the new lattice indices are unchanged, and
the product $t^2s^3$ is multiplied by $(c/m)^6$. Since $m$ decreases,
the process reaches a reduced form. This is the descent checked
in \path{Entry.reduce}.

The lattice bases used in the sign test can be chosen independently
of the sought vectors. Among pairs of positive determinant take one
of least determinant. Division with remainder in each coordinate
shows that this pair spans the lattice. Order its vectors $x,y$ by
norm and choose the sign of $y$ so that $p=-\langle x,y\rangle\ge0$.
With $d=\operatorname{Norm}(x)$, if $2p>d$, replace $y$ by $y+nx$,
where $n=\lfloor p/d+1/2\rfloor$. This preserves the span and
changes the sum of norms by $n(nd-2p)<0$. Iteration gives
$2p\le d$, the condition for the three sectors above.

For the sign test the formal proof uses the identity
\[
 \operatorname{Norm}(y)x^2-\operatorname{Tr}(x\bar y)xy+
 \operatorname{Norm}(x)y^2=0
\]
for adjacent rays $x,y$. Apply the real part or the trace after
multiplication by the fixed factor. In degree three first multiply
also by $x$ or $y$. If all mixed coefficients vanish, this relation
precludes a single nonzero endpoint coefficient. It works in
both orders without a separate discriminant calculation.

For \eqref{eq:shortrange} the searches for $P=2$ use the earlier
pair results. The cases $(P,R,S)=(3,1,1),(7,1,1)$ have respectively
$66$ and $128$ further pieces. The other $2\,548$ pieces divide
the ranges of $b$ and the first coordinate of the short vector into
disjoint intervals and residue classes. All $2\,548$ return zero
candidates. These searches complete the exclusions for $k=9,10$.

\section{The spectral inequality}\label{sec:spectral}

A square divisor of a term contributes a gain on a rational
line. The inequality below adds such gains provided no single
line takes too much of the total weight. After summation the
gains supply a multiple $GH$ of the height against a cost with
leading term $H$. If $G>1$ this can bound $H$. When $G<1$,
we must keep track of which terms supplied the gain.

We give the normalizations, since an error in the coefficient of the
height would change the conclusion at the shortest lengths. We use
\cite[Definitions~3.1--3.4 and Theorem~3.5]{EMW} over $\Q$.
The parameters here replace those of the ideal lattice. In particular
$R$ will denote the length parameter $L-1$ throughout the spectral
argument. Let $L>1$, $B=\log L$, $R=L-1$ and
\[
 \Theta=\frac{L(1-\gamma+\log(L/(L-1)))+\log(L-1)}{2(L-1)}
                 -\tfrac12\log(2\pi\exp(1)),
\]
where $\gamma$ is Euler's constant. In a totally imaginary Galois
field $E/\Q$ of degree $e$, let $T_\lambda$ consist of the conjugates
of an integral row $\lambda$ of length two. We require $T_\lambda$ to have rank two.
Put
\[
 \Xi=I_2+\exp(-4B/e)T_\lambda^*T_\lambda,\quad
 j_\lambda=\tfrac12\operatorname{avg}\log\det\Xi,\quad
 S_v=\tfrac12j_\lambda+\operatorname{avg}
                  \log\|\alpha_v\Xi^{-1/2}\|_2 ,
\]
where the averages are over the complex embeddings. At $v\mid p$
write $n_v=[E_v:\Q_p]/e$ and let $\delta_v$ be the smaller of the two
entry valuations, in units with $\nu_v(p)=\log p$.
Complete the primitive row $\alpha_v$ to a unimodular basis
$(\alpha_v,\beta_v)$ and write $\lambda=r(\alpha_v+s\beta_v)$.
For clarity, the two local bounds of \cite[Definition~3.2]{EMW} are
\[
 \nu_v(s)\ge c_v,\qquad \nu_v(\theta b_s)\ge d_v,\qquad
 s=[s^\flat]+\xi b_s\pmod{\xi^2},
\]
where $c_v\ge0$ and $d_v\le c_v$. On the left of the congruence
we use the canonical algebraic lift. The bracket is the Teichm\"uller lift of a compatible system
of $p$-power roots, with $\theta([s^\flat])=s$. Here $\xi$ generates
the kernel of evaluation. The bounds must hold for every embedding inducing $v$.
The lift may depend on the embedding, but the flag and $s$ are fixed
at $v$. For weights $w_v\ge0$ put
\[
 \Psi_v=\int_{1/L}^1\min(w_v,2c_v/u-w_v,d_v/u)\,\frac{du}{u}.
\]
The three parameters vanish outside a finite set. If half the total
weight $\sum n_v w_v$ exceeds the largest weight on one rational line
by more than $R$, then
\begin{equation}\label{eq:spec}
 \frac1R\sum_{v\ {\rm finite}}n_v(\Psi_v-w_v S_v)
 \le j_\lambda-2\sum_{v\ {\rm finite}}n_v\delta_v
          +2B+4B/e+4\Theta .
\end{equation}

\subsection{Local contributions}
Suppose $s$ is locally rational with $v_p(s)=c\ge2$.
By \cite[Lemma~15.12]{EMW} we can use $c_v=c\log p$ and
$d_v=y c_v$ with $y=1-1/l$, $2\le l\le c$ integral.
Indeed the local estimate is $(c-1)\log p$, which is at least
$yc_v$. For a reference length $1\le h<L$ take $w_v=t c_v$. In units of $c_v$ the minimum is $t$ up to $y/t$, then
$y/u$ up to $(2-y)/t$, and $2/u-t$ thereafter, with each interval
restricted to $[1/L,1]$. Integrating gives the following choices
and values of $g_l(h)=(\Psi_v-w_v\log h)/(R c_v)$.
\begin{equation}\label{eq:gain}
\begin{array}{ccc}
\toprule
 &t&g_l(h)\\
\midrule
 h\le Ly/(2-y)&\sqrt{y(2-y)L/h}&(2t-2)/R\\
 h>Ly/(2-y)&Ly/h&y(L/h-1)/R\\
\bottomrule
\end{array}
\end{equation}
Indeed the logarithmic terms are respectively
$t\log(y(2-y)L/(ht^2))$ and $t\log(Ly/(ht))$, both zero.
The choices maximize the integral less the length term, by
differentiation on either side of the second breakpoint. Thus the
gain increases weakly with $l$, also clear from the pointwise minimum.
Write $[x]=10^{-7}\lfloor10^7x\rfloor$. For a target of length
$h_j$ we use
\begin{equation}\label{eq:v}
 v_j=[g_2(h_j)],\qquad d_j=3([g_3(h_j)]-v_j),\qquad G=\sum_j v_j .
\end{equation}
The distinction between the first two orders is the source of the
kernel estimate below.

At an inactive place use the coordinate order making the ratio
integral, with $w_v=c_v=0$. The integrand before the factor $du/u$
is then $d_v/u$, since $d_v\le0$. Thus $\Psi_v=(L-1)d_v$ and moving
this term to the right of \eqref{eq:spec} costs $-n_v d_v$.

\begin{lemma}[Inactive places]\label{lem:loss}
For a primitive integral binary quadratic of nonzero discriminant
$\delta$, the inactive loss $-d_v/\log p$ can be bounded as follows
at a place over $p$. At odd $p$ the loss is zero except for
$v_p(\delta)=1$, when it is at most $1/2$. At $2$ it is zero
for odd $\delta$. For even $\delta$ the bounds are
\[
\begin{array}{c|ccccc}
 v_2(\delta/4)&0&1&2&3&\ge4\\ \hline
 \mathrm{loss}&1&3/2&1&1/2&0 .
\end{array}
\]
\end{lemma}
\begin{proof}
Normalize $v_p(p)=1$. Simple
projective roots lift over an unramified extension and have zero
defect by \cite[Lemma~15.12]{EMW}. This includes the case where
both outside coefficients are nonunits, for then the middle
coefficient is a unit by primitivity. Otherwise, after interchanging
coordinates if necessary, we have a unit leading coefficient.

Write $w^2=A$ with $0\ne A\in\mathbb Z_p$, and put $r=v_p(w)$.
Fix an embedding into $\C_p$. The base field $F_0$ of
\cite[Definition~3.2]{EMW} is the closure of $F=\Q$, so we use
$A_{\Q_p}$ with uniformizer $p$ even when $r=1/2$ and
$\Q_p(w)/\Q_p$ is ramified. By \cite[Lemma~2.7]{EMW} the
algebraic number $w$ has a canonical lift in $\mathcal D_{\Q_p}$.
Choose compatible $p$-power roots of $w$ in $\C_p$, giving a bracket
lift $Z=[w^\flat]\in A_{\Q_p}$. Write $\theta$ for evaluation,
$\xi$ for the generator of its kernel and $G_{\rm loc}$ for the
Gauss valuation. Thus $G_{\rm loc}(Z)=r$ and
$G_{\rm loc}(\xi)=v_p(p)=1$.
Since $\theta(A-Z^2)=0$, write $A-Z^2=\xi U$ in the integral ring.
Both summands on the left have Gauss valuation $2r$. Dividing
by $\xi$ loses at most one unit. Independently, integrality gives
$G_{\rm loc}(U)\ge0$, a bound we need at $p=2$ when $r=0$. Hence
\[
 v_p(\theta U)\ \ge\ G_{\rm loc}(U)\ \ge\ \max(0,2r-1).
\]
Write the canonical lift of $w$ as $Z+\xi u$ modulo $\xi^2$.
Squaring gives $A-Z^2=2Z\xi u$ modulo $\xi^2$. Cancelling $\xi$
and applying $\theta$ gives $2w\,\theta u=\theta U$. Thus
\[
 v_p(\theta u)\ge \max(0,2r-1)-r-v_p(2).
\]
We retain only the negative part of this bound. The transfer lemma
\cite[Lemma~15.12]{EMW} shows that adding an integral rational
element and dividing by a rational unit preserve the defect bound.

At an odd prime the quadratic formula permits $A=\delta$. Only
$r=1/2$ gives a loss. At two an odd discriminant gives simple
reduction. Otherwise the middle coefficient is even and completing
the square gives $A=\delta/4$ without dividing the resulting root
by two. Substituting $r=0,1/2,1,3/2$ and $r\ge2$ gives the five
entries in the table.
\end{proof}

\section{Quadratic forms and squarefree kernels}\label{sec:forms}

We use the two roots of a quadratic to collect contributions on
two lines at a single shift. Each root must be close to a different
line. Lemma~\ref{lem:lines} gives the precise separation needed.

Use the following forms $F_X=A u^2+B_1uv+C v^2$. The last two
columns give the factor $d_Q$ in the discriminant and a multiple
$g_0$ of the content $g=(A,B_1,C)$.
\begin{equation}\label{eq:forms}
\begin{array}{rllcrr}
\toprule
 D&F_X& L&G&d_Q&g_0\\
\midrule
10 &(X+5)(u^2+v^2)-10uv&8 &0.9972987&4&10\\
28 &(X+28)(u^2-uv)+(X+7)v^2&11&1.1823966&3&21\\
99 &(X+99)u^2+2Xv^2&18&1.2835966&8&198\\
130&X(u^2+v^2)-130uv&17&1.4856906&4&130\\
\bottomrule
\end{array}
\end{equation}
Write $\Delta=-d_Q X_-X_+$, with $(X_-,X_+)=(X,X+D)$ except
in the last row where $(X_-,X_+)=(X-65,X+65)$. Take all $m=k-D>0$
translations $X_i$ for which $X_-=a+i$, $0\le i<m$. For each
interior shift $j$ for which $F_{-j}$ splits over $\Q$, use the two
primitive zeros $\alpha,\beta$, up to sign. Their values under the
coefficient form of $X$ agree, say $q_j$, so
$F_X(\alpha)=F_X(\beta)=q_j(X+j)$. Put
$s_j=|\det(\alpha,\beta)|$ and $h_j^2=2q_j/\sqrt{d_Q}$.
For example the first row gives
\[
\begin{array}{c|rrrrr}
 j&1&2&5&8&9\\ \hline
 q_j&5&10&1&10&5\\
 s_j&3&8&1&8&3
\end{array}
\]
and the second gives $j=1,3,7,12,16,21,25,27$.
A line determines its shift, since $q_j>0$.

\subsection{The height cost}
Take $E=\Q(z)$ where $F_X(z,1)=0$, and $\lambda=t(Az,A)$ for
positive integers $t$ tending to infinity. Then $e=2$ and
\[
 \Xi=I_2+\exp(-2B)t^2 A
  \begin{pmatrix}2C&-B_1\\-B_1&2A\end{pmatrix},
 \qquad
 \sum_v n_v\delta_v=\log(tA)+\tfrac12\log(g/A)
\]
with the sum over finite places. The second identity follows by
multiplicativity of the Gauss norm applied to the two linear factors
and the leading coefficient. The determinant of the displayed inner
matrix is $-\Delta$. Taking its inverse and the limit gives
\begin{align*}
 j_\lambda-2\sum_v n_v\delta_v
    &=\tfrac12\log(-\Delta)-\log g-2B+o(1),\\
 S_v&=\tfrac12\log(2F_X(\alpha)/\sqrt{-\Delta})+o(1)
 \le\log h_j+\tfrac12\log(M/(M-k))+o(1).
\end{align*}
Thus the cost on the right of \eqref{eq:spec} is at most
$H-\log g+2B+4\Theta+\tfrac12\log d_Q$ in the limit.

\subsection{Primes at which two lines can be used}
Set $u=v_p(g)$, $s=v_p(s_j)$, $e_j=v_p(X+j)$ and
\[
 c=e_j+v_p(q_j)-u-s .
\]
\begin{lemma}[Separation of two lines]\label{lem:lines}
For the two primitive lines at shift $j$, suppose $c>s$ and $c\ge2$.
The two roots of $F_X$ are rational over $\Q_p$. They can be
matched bijectively to the lines with determinant valuation $c$
on each match and $s$ on each crossed pair.
\end{lemma}
\begin{proof}
Normalize the two root
vectors to have local sup norm one. The sum of the determinant
valuations against either target is $c+s$ by the Gauss norm formula.
Since $c+s>2s$, each target has a root at determinant valuation
greater than $s$. To see that these roots are distinct, complete
$\alpha$ to an integral unimodular basis $(\alpha,\gamma)$. Write
a root in the first ball as $U=x\alpha+y\gamma$ and the other
target as $\beta=b\alpha+d\gamma$. Then
\[
 v_p(y)>s,\qquad v_p(x)=0,\qquad v_p(d)=s,\qquad
 v_p(\det(U,\beta))=v_p(xd-yb)=s .
\]
Here $x$ is a unit by normalization, and $b$ is integral. Thus $U$
cannot belong to the second ball. Exchanging the targets shows that
each ball contains exactly one root, and subtracting the cross
valuation $s$ from $c+s$ gives the matching valuation $c$. Each
ball is invariant under local Galois, so its unique projective root
is rational over $\Q_p$. The local parameter is $y/x$, of valuation
$c$. This argument uses no division by $2$.
\end{proof}

Choose at most one such shift per prime. Each line of its pair
then carries half the weight, and \eqref{eq:gain} allows
$c[g_{\min(c,10)}(h_j)]\log p$. Otherwise pay the inactive loss
of Section~\ref{sec:spectral} for $\delta=\Delta/g^2$.

For $D=10$ we use this calculation when $11\le k\le28$, $H\ge20$,
and for the other forms when $k\le359$, $H\ge35$.
Replacing $S_v$ by $\log h_j$ and $\log(X+j)$ by $H$ costs
less than $0.001$ per translation. Indeed $t$ in \eqref{eq:gain}
is below $5$, and the total contact at a shift is at most
$H+\log g_0$. Bounds in the two ranges are
\[
 (1+25(H+\log10))\frac{28}{\exp H-28},\qquad
 (2+85(H+\log198))\frac{359}{\exp H-359}.
\]
If the strict weight condition in \eqref{eq:spec} fails, remove the
heaviest line and its companion. The remaining weight is at most
$2R$, giving at most $2B$ since $\Psi_v\le B w_v$ and $h_j\ge1$.
The removed shift contributes at most $0.52(H+\log10)$ or
$(H+\log198)/2$, respectively, by \eqref{eq:gain}.
In either range their sum is below $H-\log g_0$. Thus the same
bound for the rounded gains holds also in this case.

\subsection{Summing over the interval}
\begin{proposition}[Kernel inequality]\label{prop:kernelgain}
Suppose $F_k(n)$ is powerful. For $D=10$ take $11\le k\le28$
and $H\ge20$. For the other rows of \eqref{eq:forms} take $D<k\le359$
and $H\ge35$. Select any subset $J_i$ of the targets in each
translation. With the local costs $A_p$ specified below and
$C_Q=2B+4\Theta+\tfrac12\log d_Q+0.001$ we obtain
\begin{equation}\label{eq:kernel}
 m(G-1)H+\sum_{i=0}^{m-1}\sum_{j\in J_i}d_j\log K(X_i+j)
 \le m C_Q+\sum_{p<k} A_p\log p .
\end{equation}
\end{proposition}
\begin{proof}
We give the rational costs $A_p$ by a finite maximization.
Start with $v_j\log(X_i+j)$ at every target. At
$p\ge k$ any nonzero valuation is at least two. If it is odd, the
gain above this starting amount is at least $d_j\log p$ by
\eqref{eq:v}. No other target competes at this prime in that
translation. Thus the kernel term in \eqref{eq:kernel} costs
nothing at these primes.

For the four forms call the primes up to $5,7,11,13$ respectively
exceptional. Outside these sets the target coefficients and
determinants are units and no two target shifts coincide modulo
$p^2$, as one checks by splitting $F_{-j}$. For ordinary $p<k$
give each target weight $v_j$, plus $d_j$ if selected, and each
branch term weight $1/2$. Add weights at the same position across
translations to give $W_i$ at $a+i$. Take
\[
 A_p=\max_{0\le r<\min(p,k-p)}
          \sum_{\substack{0\le i<k\\i\equiv r\bmod p}} W_i .
\]
This charges even the nonsimple occurrences. A sole multiple cannot
be simple, and its higher valuation already pays for any kernel
term. Hence it suffices to consider residues with at least two
multiples.

For each exceptional prime use the following periods, in increasing
order of primes.
\[
\begin{array}{r|rrrrrr}
 D&2&3&5&7&11&13\\ \hline
 10&256&81&125\\
 28&256&729&625&343\\
 99&1024&729&625&2401&1331\\
 130&4096&729&3125&2401&14641&2197
\end{array}
\]
At each translation start with $\sum_j v_j e_j-u$. Subtract the
largest available rounded gain in prime units, or add the inactive
loss if there is no choice. Add $d_j$ for every selected multiple,
omitting valuation exactly two when $D=10$. Take the maximum over
$a$ modulo the period \emph{after} summing the translations.

For clarity, truncate $e_j$ at the exponent $r$ of the period $p^r$.
If a target reaches $r$, force that choice. It is unique since
$r>v_p(j-j')$ for distinct targets. With $f=v_p(g_0)$ we have
$r\ge2s+f-v_p(q_j)+2$, so it qualifies. Each further unit of
valuation increases the gain by at least $v_j$, and the extra
kernel charge is unchanged. Also $r\ge f+2$ at odd primes and
$r\ge f+6$ at $2$, which suffices for the content and inactive loss.
This proves that the finite maxima are valid for all lifts and
completes the derivation of \eqref{eq:kernel}.
\end{proof}

For example, take $D=10$, $k=11$ and select every target. There is
just one translation. At $p=2$ and $a=2$ the five valuations are
$(0,2,0,1,0)$ and $u=0$. No target qualifies, and
$\Delta/4=-24$ costs $1/2$ at $2$. Thus the cost is
$2v_2+v_8+d_8+1/2$, where the subscripts denote shifts.
Maximizing over $256$ residues gives this same value, $0.9282086$.
At $3$ and $5$ the maxima are $0.8099540$ and $0.1002914$,
attained at $a=1$ and $15$, respectively. With several translations
the same residue of $a$ must be used in all of them.

\section{Two small squarefree kernels}\label{sec:pair}

At length eleven, $G-1=-0.0027013$. Instead of dividing by this
negative quantity, we move the small height deficit to the right
of \eqref{eq:kernel}, where even a coarse upper bound on $H$ pays
for it. The left side retains a weighted sum of logarithms of
kernels. If every nearby pair had large kernel product, that sum
would be too large. This restricts the ratios of square roots
which need to be approximated, even for very distant intervals.

\begin{proposition}\label{prop:kernels}
Suppose $F_k(n)$ is powerful.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item If $11\le k\le28$ and $a>5\cdot10^8$, then $M<2^{208}$ and
there are two terms at distance at most eight with kernel product
below $65\,000\,000$.
\item If $29\le k\le32$, then $M<2^{90}$. Either two terms have
kernels at most $3000$ each or $M<31\cdot10^{16}$.
\end{enumerate}
\end{proposition}

\begin{proof}
The cutoff in (i) ensures $H\ge\log a>20$ as required for
$D=10$ in Section~\ref{sec:forms}. Smaller starts are checked
separately. Sum \eqref{eq:three} over the $k-2$ interior centres.
Maximize the constant and the contribution at $2$ together modulo
$8$. For each odd $p<k$ give each centre weight $Y$ and each of
its neighbours weight $7/(2\sqrt3)$. Count multiples of $p$ less
multiples of $p^2$, with these weights, maximizing over the starting
residue modulo $p^2$. This works because the neighbours differ by
two. The resulting bound on the mean of $\log_2 N$ is below $207$
throughout, giving $M<2^{208}$ and $H<145$.

Now take $D=10$ and select all five targets. In their natural order
the values of $10^7d_j$ are
\[
 1\,244\,871,\quad1\,003\,896,\quad1\,861\,515,\quad
 1\,003\,896,\quad1\,244\,871 .
\]
No target carries more than half the sum. In any translation the
weighted mean of the log kernels is therefore at least the average
of the two smallest. Choose the translation with least such mean.

We improve the bound by giving less weight to the two outer
translations. Take $\lambda_i=1$ for
$11\le k\le23$. For $24\le k\le28$ take $\lambda_i=2$ except at
the two ends, where $\lambda_0=\lambda_{m-1}=1$. Put
$W=\sum_i\lambda_i$. Multiply the estimate for translation $i$ by
$\lambda_i$ before summing in \eqref{eq:kernel}. Thus in computing
$A_p(\lambda)$ we multiply \emph{every} contribution from translation
$i$ by $\lambda_i$ before maximizing over the common starting residue.
This includes the branch terms and any inactive loss. The least mean
is at most the resulting weighted average. Hence the logarithm of the
product of the two smallest kernels in the chosen translation is at most
\begin{equation}\label{eq:pairbound}
 \frac{2}{\sum_j d_j}
 \left(C_Q+145(1-G)+\frac1W\sum_{p<k} A_p(\lambda)\log p\right).
\end{equation}
For $11\le k\le23$ the exponential of this bound is below
$19\,000\,000$. For the remaining five lengths, upper bounds in
millions, rounded upwards, are
\[
\begin{array}{c|rrrrr}
 k&24&25&26&27&28\\ \hline
 \text{equal weights}&43.4&57.5&64.9&54.0&60.8\\
 \text{half weight at the ends}&18.2&29.1&42.9&48.7&46.8
\end{array}
\]
Thus $49\,000\,000$ suffices. We retain the larger range
$65\,000\,000$ of the enumeration.

For (ii) take $D=28$, $L=11$ and give all $m=k-28$ translations
equal weight. For a choice $J=(J_i)$ put
\[
 U(J)=\frac{mC_Q+\sum_{p<k}A_p(J)\log p}{m(G-1)},\qquad
 W(J)=\frac{\sum_i\sum_{j\in J_i}d_j}{m(G-1)} .
\]
For $H\ge35$, \eqref{eq:kernel} gives $H\le U(\varnothing)$.
Suppose at most one term has kernel at most $3000$. Omit its position
$e$, or any position if there is none, and take
$J_i(e)=\{j:i+j\ne e\}$ among the eight targets. Every selected
log kernel exceeds $\log3000$. Thus
$H\le U(J(e))-W(J(e))\log3000$. The bounds below are rounded up.
\[
\begin{array}{c|rrrr}
 k&29&30&31&32\\ \hline
 U(\varnothing)/\log2&86&80&72&70\\
 \max_e\{U(J(e))-W(J(e))\log3000\}&40.260&37.739&32.227&29.631\\
 \text{maximizing position }e&7&8&8&4
\end{array}
\]
In the second row one enumerates $0\le e<k$, maximizing the local
costs for that fixed $e$ before passing to the next position.
The first row gives $M<2^{90}$ and the second is below
$\log(31\cdot10^{16})$. The program \path{check28.py} uses rational
intervals for logarithms. It compares even the rounded upper bound
$40260/1000$ with a rational lower bound for $\log(31\cdot10^{16})$.
Both bounds hold immediately if $H<35$.
\end{proof}

\subsection{The continued-fraction search}
The following observation makes the search independent of the
number of multipliers below the height bound.
Let $A<B$ be the distinct kernels, $Au^2,Bv^2$ the two terms,
$e=Au^2-Bv^2$, and $1\le |e|\le r$. Write $D'=AB$ and
$\alpha=\sqrt{D'}/A$. Then $\alpha$ is irrational and
\[
 \left|\frac uv-\alpha\right|
 =\frac{|e|}{A v^2(u/v+\alpha)}
 <\frac{r}{\sqrt{D'}v^2}.
\]
If $D'\ge4r^2$, Legendre's criterion makes the reduced fraction a
convergent. Since $\rho=\gcd(u,v)$ satisfies $\rho^2\mid e$, try
each positive multiplier $\rho$ with $\rho^2\le r$.

For $D'<4r^2$ take consecutive convergents $p/q,P/Q$ with
$Q\le v<Q'=tQ+q$, allowing $1/0$ as the initial predecessor.
Write $(u,v)=i(P,Q)+j(p,q)$. Unimodularity gives
\[
 |j|=|Pv-Qu|<v/Q'+rQ/(\sqrt{D'}v)<1+r/\sqrt{D'}.
\]
It suffices to take $|j|\le J=1+\lfloor r/\lfloor\sqrt{D'}\rfloor\rfloor$
and $1-J\le i\le t+1+J$, testing the denominator interval.
Large squares need not be formed. Starting at $(m,d)=(0,A)$, if
the current complete quotient $(\sqrt{D'}+m)/d$ has integer part $b$,
put $m'=db-m$, $d'=(D'-m'^2)/d$. At convergent index $l$ starting
at zero the difference is
\[
 e=(-1)^l(-d'i^2+2m'ij+dj^2).
\]
This follows at $l=0$ by expansion and at the next step by the
change of basis for convergents.

We use a common test for the searches here and below. For lengths
$k\in[l,u_0]$, an occurrence $q\parallel t$ with $q\ge u_0$ in the
interval suffices. In particular, at a specified term it suffices
to find such occurrences at distances $d_-,d_+$ to the left and
right with $d_-+d_+\le l$. An interval avoiding both would have
at most $d_-+d_+-1$ terms. A hit at distance zero suffices by
itself. For a pair, one can also test each placement containing
both terms.

\[
\begin{array}{cccrrr}
\toprule
 k&\text{kernel range}&r&v_{\max}&\text{pairs}&\text{trials}\\
\midrule
11\text{--}28&AB\le65\,000\,000&8&2^{104}&245\,316\,345&47\,396\,865\\
29\text{--}32&B\le3000&31&2^{45}&1\,662\,576&792\,667\\
\bottomrule
\end{array}
\]
Here $v_{\max}$ is the required bound on $v$. In the first row
the program finishes the last denominator interval or the list of
multipliers of a convergent even when this takes $v$ past the
bound. The count includes $47\,234\,026$ trials within the bound
and $162\,839$ extra trials. For the second row it suffices to
test $M\ge31\cdot10^{16}$, so both
terms exceed $31\cdot10^{16}-32$. The tests leave no placement in
either row. For $11\le k\le28$ the starts $2\le a\le5\cdot10^8$
are checked directly for a simple occurrence. After division by
primes below $23000$ any remaining cofactor greater than one in a
term is prime, since the term is below $23000^2$. The case $a=1$
was excluded by $M\ge k^3$. This completes the argument for
$11\le k\le28$.

\section{Several cube divisors}\label{sec:cubes}

A height bound alone leaves far too many starts. Choose a term
whose kernel contains a prime $p\ge k$. No other term can supply
a second factor of $p$, so the odd valuation in this term must be
at least three. Two or three such divisibilities locate a possible
interval by congruences on a single multiplier. We first count the
terms available for this purpose.

For $33\le k\le359$ use \eqref{eq:kernel} with all $J_i$ empty
and take the best bound among $D=28,99,130$ with $D<k$. All the
resulting cutoffs in the table below exceed $\exp(35)$, so the
restriction on $H$ in Section~\ref{sec:forms} is harmless.
For $29\le k\le32$ we have the remaining range of
Proposition~\ref{prop:kernels}(ii).

Let $p_i$ be the $i$th prime. At most $2^i$ terms have kernels
supported on the first $i$ primes, since the kernels are distinct.
Consequently at least
\begin{equation}\label{eq:carriers}
 N_k=\max_{1\le i\le7}
       \left(k-2^i-\sum_{p_i<p<k}\lceil k/p\rceil\right)
\end{equation}
terms have an odd valuation at some prime $p\ge k$. For $29\le k\le32$
one can take four such terms. Indeed the union of one residue class
of positions for each $7\le p<k$ has size at most $k-12$.
For lengths $28,29,31$ the sums of the ceilings for $7\le p<k$
are $16,17,19$, respectively. We include length $28$ to bound the
interior after removing both endpoints at length $30$. At length $30$ the class modulo $29$
either occupies at most one place, giving at most $1+17=18$ places
in all, or occupies both endpoints. In the latter case the other
classes occupy at most $16$ of the $28$ interior places. At length
$32$ apply the same argument modulo $31$. The bounds are $1+19$
and $2+18$. Thus at least twelve places remain, of which at most
eight have kernel supported on $2,3,5$.
In all cases choose one such prime per term. The primes are distinct
and their cubes divide the respective terms.

\begin{center}
\begin{tabular}{crrrrr}
\toprule
$[l,u_0]$&strict bound on $M$&terms&$B_*$&$T$&$(r_2,r_3)$\\
\midrule
29--32&$31\cdot10^{16}$&4&480&22000&$(31,31)$\\
33&$106\cdot10^{17}$&4&700&30000&$(32,32)$\\
34&$15\cdot10^{17}$&4&460&16000&$(33,33)$\\
35--39&$64\cdot10^{15}$&4&250&7000&$(38,38)$\\
40--43&$11\cdot10^{15}$&4&185&5000&$(42,42)$\\
44--48&$11\cdot10^{15}$&3&44&5000&$(23,0)$\\
49--60&$93\cdot10^{14}$&4&210&5000&$(59,59)$\\
61--75&$68\cdot10^{15}$&5&300&8500&$(37,74)$\\
76--90&$44\cdot10^{16}$&6&380&11000&$(44,89)$\\
91--104&$24\cdot10^{17}$&8&520&16000&$(51,51)$\\
105--123&$175\cdot10^{17}$&8&800&31000&$(61,61)$\\
124--139&$65\cdot10^{16}$&9&450&13000&$(69,46)$\\
140--359&$36\cdot10^{14}$&9&140&5000&$(44,0)$\\
\bottomrule
\end{tabular}
\end{center}

Here is the enumeration underlying the table. If any selected prime
is at least $T$, test all multiples of its cube through the bound.
Otherwise denote the required number of terms in the third column by
$N_*$ and choose $2\le a_0\le N_*$.
If $a_0$ or more primes are at least $B_*$, two corresponding terms
are within $\lfloor(u_0-1)/(a_0-1)\rfloor$ by averaging consecutive
gaps. Otherwise at least $N_*-a_0+1$ terms have primes below $B_*$.
Pair successive gaps in this list disjointly. Some triple has
diameter at most $\lfloor(u_0-1)/\lfloor(N_*-a_0)/2\rfloor\rfloor$.
In each row one can choose $a_0$ so these bounds are at most
$r_2,r_3$. When $B_*=l$ take $a_0=N_*$ and omit triples.

For ordered cube moduli $A<B<C$ take a multiple $Az$. A second
term at offset $-d$ imposes $z\equiv d A^{-1}\pmod B$. For a
triple impose also $z\equiv e A^{-1}\pmod C$. Writing $[x]_m$ for reduction modulo $m$, we obtain
$z\equiv dC[(AC)^{-1}]_B+eB[(AB)^{-1}]_C\pmod{BC}$. For pairs take
both signs of $1\le d\le r_2$. For triples take $1\le d\le r_3$,
$d-r_3\le e\le r_3$, $e\ne0,d$, and simultaneous negatives.
Test all positive multipliers in each resulting class through the
bound. Applying the two-sided test of Section~\ref{sec:pair}
gives $516\,133\,785$ tests in the first row and $7\,448\,073\,190$
in the other rows together, with no unresolved term.

\section{A reciprocal quadratic for large lengths}\label{sec:large}

To obtain more lines from one quadratic, prescribe the sum of a
root and its reciprocal. A rational slope $r$ then gives a target
at the shift $-d(r+r^{-1})$. The slopes $r$ and $r^{-1}$ come
in pairs. Choosing $d$ with many small divisors makes many shifts
integral while keeping the numerators and denominators small.
This controls the archimedean cost of the lines.

For $k\ge360$ take parameters as follows,
with $x_0=J$ except in the first row, where $x_0=120$.
\[
\begin{array}{crrrr}
\toprule
 k&d&L&J&\text{signed shifts}\\
\midrule
 360\text{--}439&30&21&185&18\\
 440\text{--}599&30&22&185&18\\
 600\text{--}739&60&25&255&24\\
 740\text{--}849&60&25&312&26\\
 850\text{--}1249&60&26&370&28\\
 1250\text{--}1999&60&28&458&32\\
 2000\text{--}2899&120&32&740&36\\
 \ge2900&120&32&975&42\\
\bottomrule
\end{array}
\]
For $X=a+x$, $x_0\le x<k-x_0$, let $z>1$ satisfy
$z+z^{-1}=X/d$. Since $(X-1)^2<X^2-4d^2<X^2$ by $M\ge k^3$,
$E=\Q(z,\sqrt{-1})$ is totally imaginary and biquadratic.
To distinguish the reduced trace from the form parameters of
Section~\ref{sec:forms}, put $g_X=(X,d)$, $N_X=X/g_X$ and $D_X=d/g_X$.
Thus $z+z^{-1}=N_X/D_X$ in lowest terms.

For each coprime pair $1\le u<v$ with $uv\mid d$,
$h=\sqrt{u^2+v^2}<L$ and $d h^2/(uv)\le J$, take
\[
 j=\pm d h^2/(uv),\qquad r=-\operatorname{sgn}(j)u/v .
\]
Use the target only when $X+j$ is in the interval. Its lines have
slopes $r,r^{-1}$, both of primitive length $h$. The shifts are
distinct by strict monotonicity of $t+t^{-1}$ on $(0,1)$.
The branch terms $X\pm2d$ are always in the interval.

\subsection{The local and archimedean estimates}
For each signed shift put
\[
 B_j=\{p:p\mid d(v^2-u^2)\ \text{or}\ p^2\mid j-j'
                 \text{ for some other signed shift }j'\}.
\]
Write $U_j(X)$ for the sum of $b\log p$ over $p^b\parallel X+j$
with $p\notin B_j$, $b\ge2$. Each such prime occurs in only one
of these sums. Write $P_d(y)=\prod_{p\parallel y,\ p\nmid d}p$.

\begin{proposition}[Cost at one centre]\label{prop:reciprocal}
Suppose $F_k(n)$ is powerful, $k\ge360$ and $M\ge k^3$. For the
parameters above and each permitted $X$ we have
\begin{equation}\label{eq:recip}
 \sum_j v_j U_j(X)\le H+2B+\log2+4\Theta-s(X)
 +\tfrac12\log(P_d(X-2d)P_d(X+2d))+\mathcal E ,
\end{equation}
where the sum uses only the available signed shifts, $s(X)$ is
the saving at primes dividing $d$ given below, and $\mathcal E<0.001$
includes the replacement of $\log(X+j)$ by $H$.
\end{proposition}

\begin{proof}
The identity
\[
 (z-r)(z-r^{-1})=z(X+j)/d
\]
and simple lifting modulo $p$ give a matching slope at valuation
$b$ in $\Q_p$. The involution exchanging $z$ and $z^{-1}$ gives
half the local weight to each line. Use \eqref{eq:gain} with $l=2$.

For an inactive place take $z$ or $z^{-1}$ integral. At $p\mid D_X$
the polynomial $D_X Z^2-N_X Z+D_X$ has a simple root at zero modulo $p$.
For odd $p\nmid D_X$ apply the inactive estimate to $N_X^2-4D_X^2$.
At $2$ with $D_X$ odd, either $N_X$ is odd and reduction is separable,
or $(N_X/2)^2-D_X^2$ has valuation zero or at least three, so the loss
is at most one.
Away from $d$ the total loss is at most
$\frac12\log(P_d(X-2d)P_d(X+2d))$. At primes dividing $d$,
subtracting the loss from $\log g_X$ still leaves at least
\[
 s(X)=\frac12\sum_{\substack{p\mid g_X\\p\ {\rm odd}}}\log p
 +\log2\begin{cases}
 {\bf1}_{2\parallel X},&2\parallel d,\\
 {\bf1}_{2\mid X},&4\mid d .
 \end{cases}
\]
Indeed when $D_X$ is odd, a loss at $2$ requires $N_X$ even,
hence $v_2(X)>v_2(d)$. In that case the loss consumes at most
one of the $v_2(d)$ units in $v_2(g_X)$. At an odd prime dividing
$d$ but not $g_X$ there is no loss, while at any odd divisor of
$g_X$ the loss is at most half a unit.

Let $\lambda=(a_1,a_2)=b(N_X+2D_X)(z,1)/(1+z)$, with $b$ a positive
integer tending to infinity. The sum and product of its entries are
$b(N_X+2D_X)$ and $b^2D_X(N_X+2D_X)$, so both are integral. Two embeddings
give the row $(a_1,a_2)$ and two give $(a_2,a_1)$. Thus
\[
 T^2=a_1^2+a_2^2=b^2N_X(N_X+2D_X),\qquad
 \eta=\frac{2a_1a_2}{T^2}=\frac{2d}{X}.
\]
Adding the four outer products in $T_\lambda^*T_\lambda$ gives
\[
 \Xi=I_2+2T^2\exp(-B)\begin{pmatrix}1&\eta\\ \eta&1\end{pmatrix}.
\]
At a finite place, twice the smaller valuation equals the sum minus
the absolute difference. Since $a_1/a_2=z$, this gives
$2\delta_v=\nu_v(a_1a_2)-|\nu_v(z)|$. For $p\nmid D_X$ both $z$
and its inverse are integral. For $p\mid D_X$ the trace has negative
valuation, so the two summands $z,z^{-1}$ have unequal valuations
and $|\nu_v(z)|=v_p(D_X)\log p$. Consequently
\[
 2\sum_{v\ {\rm finite}}n_v\delta_v
 =\log\bigl(b^2D_X(N_X+2D_X)\bigr)-\log D_X=2\log T-\log N_X .
\]

The eigenvalues of $\Xi$ are $1+2T^2\exp(-B)(1\pm\eta)$.
Their product gives $j_\lambda\le2\log T+\log2-B+o(1)$. Bounding
$\|\alpha_v\Xi^{-1/2}\|_2$ by $h$ divided by the square root of
the smaller eigenvalue cancels the term $\log T$ in $j_\lambda/2$.
Hence $S_v\le\log h-\frac12\log(1-\eta)+o(1)$. Applying \eqref{eq:spec}
with $e=4$ and taking limits gives
\eqref{eq:recip}.
Here $v_j$ is as in \eqref{eq:v}. If there are $r_0$ signed
shifts, the error including replacement of $\log(X+j)$ by $H$
is bounded by
\[
 1.01\,d\,5r_0\,\frac{3\log k}{R(k^3-k)}+
 \frac{2.34}{k^2-1}<0.001 .
\]
Indeed $t<5$, $G<2.34$ and $\log M/(M-k)$ decreases for $M\ge k^3$.
If stability fails, the same paired-line argument as before bounds
the sum by $H/4+2B<H-\log d$, since every $v_j<1/4$.
This also covers the missing targets at the ends in the first row.
\end{proof}

\subsection{Averaging}
Let $m=k-2x_0$, $C=2B+\log2+4\Theta+0.001$ and let $S_m$
be the lower bound on $\sum_X s(X)$ obtained by counting complete
periods. For each signed shift and both branch shifts take the
integer interval
\[
 I_j=[\max(0,x_0+j),\min(k,k-x_0+j)).
\]
For the branches alone use $v_j=1/2$ and $B_j=\{p:p\mid d\}$.
The total cost of simple factors at $p<k$ outside the respective
$B_j$, in units of $\log p$, is at most
\[
 A_p=\max_{0\le r<\min(p,k-p)}
 \sum_{j:p\notin B_j}v_j
 \left(\#\{i\in I_j:i\equiv r\pmod p\}
                    -\left\lfloor |I_j|/p^2\right\rfloor\right).
\]
This follows by removing multiples of $p^2$ from multiples of $p$.
For $k\ge2600$ the cruder count $\lceil m/p\rceil$ suffices in
place of the cardinality.

\begin{proposition}[Averaged height bound]\label{prop:averaged}
Under the hypotheses of Proposition~\ref{prop:reciprocal}, put
$B_0=\sum_j v_j|B_j|$ over the signed shifts. For $k\ge440$,
\begin{equation}\label{eq:big}
\begin{split}
 ((G-1)m-B_0)H
 &\le m C-S_m+\sum_{p<k}A_p\log p\\
 &\quad+\sum_{j\ {\rm signed}} v_j
            \sum_{p\in B_j}v_p((m-1)!)\log p .
\end{split}
\end{equation}
For $360\le k\le439$ use the replacements below for the
coefficient of $H$ and the last sum.
\end{proposition}
\begin{proof}
For $k\ge440$ all intervals have length $m$. For a signed shift
and $p\in B_j$, remove a term of highest valuation. At level $p^b$
at most $\lfloor(m-1)/p^b\rfloor$ multiples remain. Hence the full
cost is at most $H+v_p((m-1)!)\log p$.
Summing \eqref{eq:recip} gives \eqref{eq:big}.
The branch shifts enter only the simple-factor sum.

For $360\le k\le439$ charge all signed shifts involving a given
bad prime together. Put
\[
 W_p(i)=\sum_{\substack{j\ {\rm signed}\\p\in B_j}}v_j{\bf1}_{i\in I_j},
 \qquad b_p=\max_i W_p(i),\qquad
 C_{p,t}=\max_{r\bmod p^t}\sum_{i\equiv r\bmod p^t}W_p(i)
\]
on $0\le i<k$. At $p^t\ge k$ the last maximum equals $b_p$,
and no exponent exceeds $H/\log p$. Thus in \eqref{eq:big}
replace $(G-1)m-B_0$ and the final double sum by
\[
 \sum_{j\ {\rm signed}}v_j|I_j|-m-\sum_p b_p,\qquad
 \sum_p\log p\sum_{t\ge1,\ p^t<k}(C_{p,t}-b_p),
\]
respectively.
\end{proof}

\subsection{The infinite range}
For $k\ge12000$ the last row gives $m=k-1950$,
$G=2.3307938$, $B_0=9.9913856$ and $C<3.2$.
Fix a shift and a prime $p$. Number its terms from $0$ to $m-1$,
and let $t$ maximize the valuation. At each other index $i$ the
valuation is at most $v_p(|i-t|)$, by subtraction. Thus the cost
in prime units away from $t$ is at most
\[
 v_p(t!(m-1-t)!)\le v_p((m-1)!).
\]
At $t$ a bad prime costs at most $H$ in logarithmic units.
For the good primes only simple occurrences count, so their
total cost at their respective maxima is at most
$\vartheta(k)=\sum_{p\le k}\log p$. Including the two half-weight branches gives
\[
 (G-1-B_0/m)H\le C+(G+1)
 \frac{\log((m-1)!)+\vartheta(k)}{m}.
\]
We have $\vartheta(k)\le k\log4$ by induction, since primes in
$(u+1,2u+1]$ divide $\binom{2u+1}{u}\le4^u$.
Also $\log((m-1)!)\le m\log m-m+1$ by integration. As $m\ge10050$,
the fraction is at most $\log k+0.66$, giving
\[
 H\le\frac{3.2+3.34(\log k+0.66)}{1.33-11/10050}
   <2.52\log k+4.1<3\log k .
\]
This contradicts $M\ge k^3$. Evaluating \eqref{eq:big} for
$1050\le k<12000$ gives the same strict inequality $H<3\log k$.

\subsection{The remaining cube multiples}
The finite evaluations below $1050$ give the following bounds.
The third column counts prime--multiplier pairs, so the same term
may occur more than once.
\[
\begin{array}{crr}
\toprule
 {[l,u_0]}&\text{strict bound on }M&\text{pairs}\\
\midrule
360\text{--}439&12\cdot10^{16}&70\,316\,704\,845\\
440\text{--}449&10^{17}&38\,358\,609\,122\\
450\text{--}459&17\cdot10^{15}&6\,137\,601\,814\\
460\text{--}479&45\cdot10^{14}&1\,577\,502\,959\\
480\text{--}509&13\cdot10^{14}&404\,757\,875\\
510\text{--}599&6\cdot10^{14}&162\,451\,271\\
600\text{--}1049&2\cdot10^{13}&4\,047\,179\\
\bottomrule
\end{array}
\]
Since $n\ge k^3-k\ge k^2$, input (ii) gives a prime $p\ge k$
with odd valuation. Some term $t$ must therefore be divisible
by $p^3$. For each prime $p\ge l$ and each multiple $t$ of $p^3$
through the indicated bound, test both $[t-r,t]$ and $[t,t+r]$
with $r=\lfloor(l-1)/2\rfloor$. One of these intervals is contained
in the original interval. Each has a term divisible exactly once
by some prime $q\ge u_0$. For example on the right take
$\delta=(-t)\bmod q$ and check $\delta\le r$ and
$q^2\nmid t+\delta$. The test is periodic modulo $q^2$ in the
multiplier of $p^3$, and negating that multiplier gives the left
test. No side remains without a witness.

\section{Proof of the theorem}\label{sec:proofs}

\subsection{Numerical comparisons}
The decimals used for the cutoffs are rational bounds.
For example, after removing powers of two one can enclose
$\log x$ on $1\le x\le2$ by summing the series for
$2\operatorname{artanh} z$, $z=(x-1)/(x+1)$. After $s$ terms
the omitted part lies between zero and
$2z^{2s+1}/((2s+1)(1-z^2))$. Use upper or lower endpoints
according to the sign of each multiplier. For the bound on $\Theta$
one may use $\gamma>0.577$ from
$\sum_{j=1}^{4096}1/j-\log4097$ and
$\frac12\log(2\pi\exp(1))>1.418$. Floors in \eqref{eq:gain}
are checked by raising positive quantities to integer powers.
The rational comparisons and the enumerations are supplied
separately so that checking the height reductions does not require
repeating the longest searches.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Sections~\ref{sec:short} and~\ref{sec:lattice} exclude $3\le k\le10$.
The pair search of Section~\ref{sec:pair} excludes $11\le k\le28$
and reduces $29\le k\le32$ to the first row of the cube search in
Section~\ref{sec:cubes}. That search covers through $359$.
Section~\ref{sec:large} excludes $360\le k\le1049$ by one cube
divisor and larger $k$ by the incompatible height bounds.
\end{proof}

\section{Remarks}\label{sec:remarks}
At length three there are two independent tasks. One must bound
the centres that can occur and one must exclude every centre in
that range. The weighted bound in \eqref{eq:three} makes the second
task feasible by shortening the range of $h$ as $b$ increases.
At length eleven the argument reverses the order of the search.
One first enumerates the pair of kernels and only then recovers
the two terms. A bound on the largest term alone would lose the
information used at this step.

\section{Verification and disclosure}\label{sec:status}

\subsection*{What Lean establishes}
The files in \cite{Records} include the proofs of Section~\ref{sec:inputs}
and the change of indexing $a=n+1$. In Table~\ref{tab:check},
Nanoda checks the proofs with their dependencies in a second kernel.
Comparator checks the statement against a reference using the same
premise definitions. Neither proves the hypotheses.

\begin{table}[htbp]
\caption{All-length deductions in \texttt{E137Cert}. Counts refer to
top-level hypotheses. In each row the first input groups several hypotheses.}\label{tab:check}
\centering
\begin{tabular}{@{}lccc@{}}
\toprule
Lean declaration & Premises & Nanoda & Comparator\\
\midrule
\path{all_widths} & 14 & Yes & Matched\\
\path{all_widths_after_scan} & 13 & Yes & Matched\\
\path{all_widths_from_local} & 13 & Yes & Matched\\
\path{Lattice.all_widths_reduced} & 13 & Yes & Matched\\
\bottomrule
\end{tabular}
\end{table}

Comparator rejected $k\ge2$ in each row and a change from $31$ to $30$
in \path{test2} in the last. Row two supplies \path{small_starts} for
$2\le a\le5\cdot10^8$ at $12\le k\le28$. Deleting an endpoint
handles eleven. Row three proves the averaging step for $k\ge12000$.
Row four uses the shorter ranges of Section~\ref{sec:shorten}.

\subsection*{Checking the statement}
One AI reviewer wrote a Lean specification from the manuscript alone.
Another translated the Lean declarations back into English without
seeing the manuscript. A third, given $28$ pairs of clauses without
the key, accepted the $14$ faithful pairs and detected all seven
changes in each language.

Lean proves that the conclusions agree, including at $n=0$.
Nanoda checked all four proofs and \path{Round137.round_trip},
which derives the conclusion from the thirteen inputs as read from
Appendix~\ref{app:premises}. The same centre choice governs selection
and coverage. In (13) Lean verifies the rounding step. The pointwise
estimate remains a hypothesis.

\subsection*{Search certificates}
Lean checks Pratt witnesses \cite{Pratt} and job assignments.
A separate kernel replay covers the integral reduction of
Section~\ref{sec:lattice}, termination of Gauss reduction from
a spanning basis and survival of a solution under the sign and
norm tests. We still need to verify that the programs supply spanning
bases, apply the remaining filters correctly and exhaust each range.

\subsection*{Hypotheses from the literature}
We use Theorems~1.1, 3.5 and 15.3 and Lemmas~2.7 and 15.12
of \cite{EMW} as normalized in Sections~\ref{sec:cited}
and~\ref{sec:spectral}. The changes of forms in Sections~\ref{sec:forms}
and~\ref{sec:large} require the spectral inequality itself.

\subsection*{Use of AI systems}
The author developed and operated the Jocelyn research harness.
Using Lean and exact arithmetic, agents in Jocelyn produced the
counting results \cite{Counting} and the arithmetic argument in
Section~\ref{sec:inputs}. The latter combines bounds on products
of squarefree kernels with restrictions on their prime factors.

For $k\ge1050$, the lower bound $M\ge k^3$ from this work
contradicts the spectral upper bound. For $360\le k\le1049$,
the odd-valuation theorem forces a prime cube into any putative
example and makes the search over its multiples sufficient. The
lower bound also gives the distinctness of the kernels used in
Sections~\ref{sec:pair} and~\ref{sec:cubes}.

AI coding assistants operated by the author outside the harness
contributed further mathematical arguments and formal proofs,
implemented finite searches, checked computational records and
prepared and revised this manuscript. The author chose the problem,
set the research objectives, selected the results and commissioned
the reviews, and takes responsibility for the manuscript. All
mathematical reviews to date were carried out by AI systems.
There has been no human mathematical review.

\subsection*{Independent computations}
A second implementation of Section~\ref{sec:pair}, using adjacent
rational rays, agreed with the pair counts in both rows and all
twelve parts of the first row. A separate sieve covered the starts
$2\le a\le5\cdot10^8$ at lengths $11$ through $28$. In
Section~\ref{sec:cubes} a second implementation reproduced all
$39$ counts, with no unresolved placement in $7\,964\,206\,975$
tests. In Section~\ref{sec:large} a second sieve found witnesses on
both sides of all $116\,961\,675\,065$ prime--multiplier pairs.

For lengths three and four we checked the compiled cutoffs by integer
inequalities for every $b$. For lengths six through ten,
\path{centres.py} checks the choice of centres modulo prime squares.
A second enumeration of the direct ranges at nine and ten reproduced
all $13$ counts and left none of $731\,130\,596$ trials unresolved.
For the complementary lattice ranges at these lengths we repeated
one job. Independent enumeration of the full lattice ranges at
three, four, nine and ten remains outstanding.

\subsection*{What a replay establishes}
Witnesses exclude all $54$ listed centres. Completeness also requires
the parametrization of Section~\ref{sec:lattice} and coverage within
each job. Checks of assignments and results for $418$ jobs at length
three, $2\,543$ at four and $2\,548$ at nine and ten detect a missing
job but can miss a skipped branch.

\subsection*{Reproduction}
The guide in \cite{Records} gives the inputs, commands and receipts.
The numerical checks use \path{limits.py} in Section~\ref{sec:short},
\path{check_weights.py} and \path{check28.py} in
Proposition~\ref{prop:kernels}, \path{verify.py} in Section~\ref{sec:cubes}
and \path{numerics.py} with \path{audit.py} in Section~\ref{sec:large}.

\section*{Acknowledgements}
The author thanks the Mathlib community for the formal library used here.

\appendix
\section{Lean declarations}\label{app:lean}

In Section~\ref{sec:inputs}, (i) is \path{es75_subcubic_all_k}.
For (ii) the prefix \path{es75_l2_even_large_prime_impossible_}
takes the suffixes \path{small_band}, \path{band} and \path{tail}
on $360$--$506$, $507$--$999$ and $1000$--$1049$, respectively.
All four sources are in \path{supplementary/extension/}.

\begingroup
\raggedright
Table~\ref{tab:lean} uses the namespaces \path{WidthThree.CompleteClosure}
(rows 1--2), \path{FixedWidth.WidthFourFiveClosure} (rows 3--6)
and \path{E137Cert} thereafter. Row 2 requires \path{EMWConsecutiveTriple},
\path{EMWOddCenterHeightBound} and \path{OddLatticeEnumerationComplete}.
The last follows from \path{BoundedThreeSearch} by \path{tighten_three}.
Rows 4 and 6 require the length-three conclusion and
\path{WidthFourSixClassesClosed}.
\par
\endgroup

\begin{table}[!ht]
\renewcommand{\arraystretch}{0.93}
\centering
\caption{Scope of the formal checks.}\label{tab:lean}
\begin{tabular}{@{}ll@{}}
\toprule
Statement & Declaration\\
\midrule
Exclusion of the $54$ centres & \path{all_54_certified_pairs_excluded}\\
Length three, conditional & \path{erdos137_width_three_closed}\\
Reduction modulo $36$ & \path{width_four_reduces_to_six_classes_mod_36}\\
Length four, conditional & \path{erdos137_width_four_closed}\\
Four implies five & \path{k4_implies_k5}\\
Length five, conditional & \path{erdos137_width_five_closed}\\
\midrule
Bounds on $b$ & \path{kernel_cap}, \path{familyC_cap}\\
Bounded enumeration suffices & \path{tighten_three}\\
Simple prime in an interval & \path{hit_window}\\
Length-four list & \path{excluded_four}\\
Additional centres & \path{excluded_three_factor}\\
Residual list & \path{excluded_tail}\\
Endpoint deletions & \path{seven_to_six}, \path{eleven_to_ten}\\
Range and stride coverage & \path{covered} and $19$ instances in \path{Manifest.lean}\\
Lattice loops and sectors & \path{final24_loops}, \path{Sectors.reaches_primitive}\\
Norm and height cutoffs & \path{Cutoffs.both_sides}, \path{Cutoffs.height_safe}\\
Interior vectors & \path{Branches.sign_test}, \path{Branches.interior}\\
Termination & \path{Branches.finite_tree}\\
Integral lattice reduction & \path{Entry.reduce}, \path{Entry.represented}\\
Basis reduction and sectors & \path{Entry.gaussHit}, \path{Entry.safe}\\
Centre to lattice & \path{Entry.oddCentre}, \path{Entry.fourCentre}, \path{Entry.lateCentre}\\
Discriminants & \path{Branches.rayTwo_disc}, \path{Branches.rayThree_disc}\\
\midrule
Arithmetic inputs & \path{arithmetic_lower}, \path{arithmetic_odd}\\
Residue filter & \path{KernelFilter.all_safe}\\
Earlier pair search & \path{Reuse.fits}, \path{Reuse.filtered}\\
Averaging & \path{PrimeCost.interval}, \path{PrimeCost.averaged}\\
Prime cubes at $29\le k\le359$ & \path{Coverage.enough}\\
Large lengths, conditional & \path{Bands.large}\\
Small starts at $12\le k\le28$ & \path{small_starts}\\
Cube centres & \path{Cube.cubes}\\
\bottomrule
\end{tabular}
\end{table}

\clearpage
\section{Hypotheses of the reduced deduction}\label{app:premises}
The thirteen inputs to \path{Lattice.all_widths_reduced} are listed
in the order of \path{lattice/AfterTails.lean}. In \cite{EMW},
Theorem~1.1 gives the progression exclusion used in (1) and (2),
and Theorem~15.3 gives the three-term estimate \eqref{eq:three}
used in (1), (2) and (5). Items (5), (7), (9), (11) and (13) use
the spectral inequality of \cite[Theorem~3.5]{EMW} with
Lemmas~2.7 and~15.12 of the same paper.

An \emph{estimate} is a derivation here with numerical bounds.
A \emph{search} is a finite enumeration whose completeness the
deduction assumes. A hit is a prime occurring exactly once in the
indicated product, subject to any stated lower bound.

\begin{enumerate}[leftmargin=*,label=\textup{(\arabic*)},itemsep=4pt]
\item \path{first} \emph{(\cite{EMW}, estimates and searches).}
The progression exclusion rules out three consecutive powerful terms.
Equation~\eqref{eq:three} gives the odd-centre and length-four estimates
in Section~\ref{sec:short}. The other two inputs require coverage of
the reduced lists at lengths three and four. A hit in $N-1$ also
suffices, at a prime $\ge3$ or $\ge5$, respectively.
\item \path{select} \emph{(\cite{EMW}, estimates and residue tests).}
At $k=6,8,9,10$, assuming the smaller lengths excluded and $M\ge k^3$,
a counterexample gives a centre and bound from Section~\ref{s:centres}.
The choice uses the progression exclusion and \eqref{eq:three}.
\item \path{oldList} \emph{(search).} For $k=6,8$ the bounded search
of Section~\ref{s:centres} with $P=3,6$ gives a listed centre or a hit
in the interval.
\item \path{filtered} \emph{(search).} For $k=9,10$ every centre
retained by the residue tests and bounds of Section~\ref{sec:shorten}
gives a hit. This uses both the direct and lattice searches.
\item \path{pairBound} \emph{(\cite{EMW} and estimates).}
For $12\le k\le28$, $a>5\cdot10^8$ and $M\ge k^3$,
Proposition~\ref{prop:kernels}(i) gives $M<2^{208}$ and two terms
within distance eight with kernel product at most $64\,999\,999$
in any counterexample.
\item \path{test1} \emph{(search).} Every such distinct-kernel pair
gives a hit by Section~\ref{sec:pair}. In both pair tests $\gcd(u,v)^2$
is at most the distance bound.
\item \path{dichotomy} \emph{(\cite{EMW} and estimates).}
For $29\le k\le32$ and $M\ge k^3$, Proposition~\ref{prop:kernels}(ii)
gives either $M<31\cdot10^{16}$ or $M<2^{90}$ and two terms within
distance $31$ with kernels at most $3000$ each in any counterexample.
\item \path{test2} \emph{(search).} For $29\le k\le32$ and
$31\cdot10^{16}\le M<2^{90}$, each such distinct-kernel pair gives
a hit by Section~\ref{sec:pair}.
\item \path{midBound} \emph{(\cite{EMW} and estimates).} For $33\le k\le359$
a counterexample with $M\ge k^3$ lies below the corresponding strict
bound in Section~\ref{sec:cubes}.
\item \path{multiSieve} \emph{(search).} For $29\le k\le359$ below
the bounds of Section~\ref{sec:cubes}, every placement with the required
prime cubes gives a hit.
\item \path{finite} \emph{(\cite{EMW} and estimates).} For $360\le k<12000$
a counterexample with $M\ge k^3$ satisfies the logarithmic bound
in its row of \path{Bands.actual}, by Proposition~\ref{prop:averaged}.
\item \path{sieve} \emph{(search).} For each finite cube-search row
in Section~\ref{sec:large}, every permitted prime multiple has both
the left and the right witnesses specified there.
\item \path{localBound} \emph{(\cite{EMW} and estimates).} For $k\ge12000$
and $M\ge k^3$, the pointwise estimate of
Proposition~\ref{prop:reciprocal} gives \path{PrimeCost.Local} at each
of the $k-1950$ centres of a counterexample. The Lean proof
\path{Round137.raw_to_release} bounds the constant, including the
change of logarithms, by $3.19+0.001G<3.2$ and checks the $42$ signed
shifts and both branches.
\end{enumerate}

\end{document}